\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
\fi
\usepackage{microtype,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Curve periods and low-complexity digit expansions},
 pdfsubject={Linear disjointness in different bases and approximation with logarithmically many digit errors}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathcal F}
\newcommand{\K}{\mathcal K}
\newcommand{\ooQ}{\overline{\mathbb Q}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\calV}{\mathcal V}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\heightof}{\operatorname{ht}}
\begin{document}
\begin{center}
{\fontsize{17}{21}\selectfont\bfseries Curve periods and low-complexity digit expansions\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
We prove that the field generated by all real numbers with \(O(n)\)
distinct blocks of \(n\) digits in some integer base is linearly disjoint
over \(\Q\) from the field of curve periods. Each generator may use a
different base. This extends von Liechtenstein's theorem for automatic
numbers with fixed input and output bases. The conclusion still holds
if changing \(O(\log M)\) digits in each prefix of length \(M\)
suffices to meet a uniform linear bound on block counts. Each prefix
may use a different comparison word.
For every real irrational algebraic over the curve-period field,
we prove that the minimum number of changes for any fixed linear
bound grows faster than \(\log M\).
We also bound how far one must read. For example, for every \(C\ge1\)
there is an integer \(L\) such that the first \(Ln\) decimal digits of
\(\sqrt{\pi}\) contain more than \(Cn\) distinct blocks of length \(n\)
for all sufficiently large \(n\).
Combining our result with Chen's independence theorem, we show that
\(\pi,x,y\) are algebraically independent whenever \(x,y\) are irrational
and the binary expansion of \(x\) and decimal expansion of \(y\) both
have linear block complexity.
\end{abstract}

\section{Two numbers made from \texorpdfstring{\(\pi\)}{pi}}

Count up in steps of \(\pi\), starting at zero. At each step the
integer part increases by three or four. Write a zero for three and
a one for four. Now count up in steps of \(1/\pi\), writing the
increase itself, either zero or one. Read the first record in binary
and the second in decimal. This gives
\[
\begin{aligned}
 x&=(0.000000010000001000000100000010\ldots)_2,\\
 y&=(0.000100100100100100100100010010\ldots)_{10}.
\end{aligned}
\]
The first \(N\) digits of \(x\) contain exactly \(\floor{N\pi}-3N\)
ones. Those of \(y\) contain \(\floor{N/\pi}\). The limiting
frequencies are \(\pi-3\) and \(1/\pi\). Either record therefore
determines \(\pi\).

\emph{Can any nonzero polynomial with rational coefficients vanish
at \((\pi,x,y)\)?} We prove that the answer is no. In fact, one can
replace these two records by any two digit strings of linear block
complexity in the indicated bases, provided neither is eventually
periodic. Chen's theorem~\cite[Theorem~3]{Chen} already
gives algebraic independence of the two resulting numbers.
We show that it persists when we adjoin \(\pi\), and even the entire
field of curve periods.

\subsection{The field theorem}

For a finite or infinite word \(w\), let \(p_w(n)\) count its distinct
contiguous blocks of length \(n\), allowing overlaps. We say that an
infinite word has \emph{linear block complexity} if \(p_w(n)\le Cn\)
for some \(C\) and all \(n\ge1\). Write \(w_b(x)\) for the fractional
digits of \(x\in\R\) in an integer base \(b\ge2\), using the terminating
expansion when there is a choice. Put
\[
 \K=\Q\bigl(x\in\R:\ w_b(x)\text{ has linear block complexity
 for some }b\ge2\bigr).
\]

Let \(\F\subset\C\) be the field generated over \(\ooQ\) by iterated
integrals of regular algebraic one-forms on smooth affine curves over
\(\ooQ\), along piecewise \(C^1\) paths with algebraic endpoints.
We use the definition in OpenAI~\cite{OAI}. For instance, integrating
\(\mathrm dz/z\) once around the unit circle from \(1\) to \(1\)
gives \(2\pi i\), so \(\pi\in\F\). Integrating the same form along the
segment from \(1\) to \(2\) gives \(\log 2\).

\begin{theorem}\label{thm:main}
The fields \(\K\) and \(\F\) are linearly disjoint over \(\Q\).
In other words, if \(\beta_1,\ldots,\beta_r\in\F\) are linearly
independent over \(\Q\), then
\[
 \beta_1\theta_1+\cdots+\beta_r\theta_r=0,\qquad \theta_i\in\K
 \quad\Longrightarrow\quad \theta_1=\cdots=\theta_r=0.
\]
\end{theorem}

The bases in Theorem~\ref{thm:main} can coincide or satisfy
multiplicative relations. The generators can satisfy relations too.
For example, shifting a binary record one place to the left replaces
\(x\in[0,1)\) by \(2x-\floor{2x}\). The theorem says that adjoining
curve periods introduces no new linear relations among elements of
\(\K\). To see the symmetry, expand the coefficients of a putative
\(\F\)-linear relation in a rational basis of their span and apply the
display to that basis. Thus a rationally independent list in \(\K\)
stays independent over \(\F\).

In particular \(\K\cap\F=\Q\). Since \(\ooQ\subset\F\), an irrational
element of \(\K\) is transcendental over \(\Q\). Its powers therefore
remain linearly independent over \(\F\). This applies even to
quotients of polynomial expressions in the original generators,
whose own digits may be hard to describe.

\begin{corollary}\label{cor:bases}
Let \(b_1,\ldots,b_s\) be multiplicatively independent integers at
least two. For each \(i\), let \(x_i\) be irrational with \(w_{b_i}(x_i)\)
of linear block complexity. Then \(x_1,\ldots,x_s\) are algebraically
independent over \(\F\). In particular
\(\pi,x_1,\ldots,x_s\) are algebraically independent over \(\Q\).
One may take one such \(x_p\) for every prime base \(p\) simultaneously.
\end{corollary}

\begin{proof}
Each \(x_i\) is transcendental by Adamczewski and
Bugeaud~\cite[Theorem~1]{AB}, or by Theorem~\ref{thm:main}.
The numbers \(1/b_i\) are jointly multiplicatively independent and
have absolute value less than one at the real place. Apply
Chen~\cite[Theorem~3]{Chen} to the digit series at these arguments.
His indexing starts with exponent zero, so the values are
\(b_i(x_i-\floor{x_i})\). Hence the \(x_i\) are algebraically
independent over \(\Q\).

Every finite list of distinct monomials in the \(x_i\) is now
rationally linearly independent. Theorem~\ref{thm:main} preserves
this independence over \(\F\). Since \(\pi\) is transcendental, a
nonzero rational polynomial in \(\pi\) and the \(x_i\), grouped by
these monomials, has at least one nonzero coefficient in \(\F\).
The last assertion follows by considering any finite list of primes.
\end{proof}

\subsection{Why the opening example works}

For \(0<\alpha<1\) irrational, put
\[
 d_j(\alpha)=\floor{j\alpha}-\floor{(j-1)\alpha}\quad(j\ge1).
\]
The limiting frequency of ones is \(\alpha\), so this word cannot be
eventually periodic. In a block of \(n\) digits beginning after
\(k\) steps, the number of ones in the first \(j\) positions is
\(\floor{t+j\alpha}\), where \(t=\{k\alpha\}\) and \(1\le j\le n\).
As \(t\) ranges over \([0,1)\), these counts change only at the \(n\)
points \(1-\{j\alpha\}\). They determine the block, and the floors
are right-continuous. There are at most \(n+1\) blocks.

Use \(\alpha=\pi-3\) for \(x\) and \(\alpha=1/\pi\) for \(y\).
The bases 2 and 10 are multiplicatively independent, as one sees by
first comparing powers of 5. Corollary~\ref{cor:bases} applies.

For the Hecke--Mahler series \(H_\alpha(z)=\sum_{j\ge0}\floor{j\alpha}z^j\),
we have \(\sum_{j\ge1}d_j(\alpha)z^j=(1-z)H_\alpha(z)\) for \(|z|<1\).
De Jes\'us~\cite[Theorems~1--4 and \S10]{DeJesus}
studies values at several arguments, rational dilations of a slope
and a relative independence result with the slope itself.
Here the two slopes can be chosen independently. In our example they
cannot even have the form \(\{a\theta\},\{b\theta\}\) for a common
\(\theta\) and positive rationals \(a,b\). Otherwise \(1,\pi-3,1/\pi\)
would be rationally dependent. Multiplication by \(\pi\) would then
give a nonzero polynomial of degree at most two vanishing at \(\pi\).

\subsection{Earlier work and the obstacle}

Adamczewski and Bugeaud~\cite[Theorem~1]{AB} proved that
\(p_{w_b(x)}(n)/n\to\infty\) for algebraic irrational \(x\).
Denkta\c{s}~\cite{Denktas} deduced the corresponding statement for
irrational \(x\in\F\) from the curve-period Subspace Theorem.
Darling~\cite[Theorem~A]{Darling} also bounded how closely a word of
linear block complexity can match such an \(x\).
These statements concern membership in \(\F\). An irrational root
of a polynomial with coefficients in \(\F\) need not be available
as a coefficient in the Subspace Theorem.

Krisman~\cite[Theorem~1.1]{Krisman} treated transcendence over \(\F\)
for lacunary sums. Von Liechtenstein~\cite[Theorem~1]{VL} proved
linear disjointness for the field generated by automatic numbers
with one fixed pair of bases. A finite automaton reads the index
in the first base and outputs the corresponding digit in the second.
For input base \(k\), choose \(n\le k^m<kn\). In an aligned block of
\(k^m\) indices, a fixed prefix is followed by every possible suffix
of length \(m\). Apart from the initial block, the output block depends
only on the state after the prefix. Every length-\(n\) block is determined
by an offset and two adjacent aligned blocks. This gives \(O(n)\)
possibilities. Theorem~\ref{thm:main} allows arbitrary words with
that bound and removes the common choice of bases.

The difficulty is that the aligned blocks also gave a common
arithmetic scale. With word complexity alone we get repeated blocks
at irregular positions. Even their shifts can involve several
different bases. We use a version of Chen's finite factor
decomposition~\cite[Lemma~2.1]{Chen}, which builds on Lyapunov
Weaver~\cite[\S3]{Weaver}. A rational \emph{weight} stores a block's
digits. Its coefficient records where copies of the block occur.
We keep the same weights as we increase the precision. This lets us
use a relation found at one precision to eliminate a weight at every
precision, as in von Liechtenstein~\cite[\S\S2--3]{VL}. We use the
ordered monomials of Chen~\cite[\S4]{Chen} to control the cost of
the shifts. Long~\cite[\S\S5--6]{Long} uses a related dimension
comparison for the fields of E-values and Mahler values.

Section~\ref{sec:errors} shows how far the digit hypothesis can be
relaxed. We can even overwrite parts of the first record so that
every finite binary word occurs, while preserving both the frequency
of ones and algebraic independence of the new value from \(\pi\).

\section{Finite prefixes and digit errors}\label{sec:errors}

How much of the digit record do we need? We can count blocks of
just one length in a sufficiently long prefix. Alternatively we can
count blocks of every length in a nearby word. This gives a different
kind of freedom, since changing just one digit can introduce \(n\)
new blocks of length \(n\).

For a fixed base \(b\), write \(w[0,M)\) for the first \(M\) digits of
a word \(w\), now numbering positions from zero. For \(C\ge1\) let
\(\calV_b(C,M)\) consist of the words \(v\) of length \(M\) on
\(\{0,\ldots,b-1\}\) such that
\[
 p_v(n)\le Cn \qquad (1\le n\le M).
\]
Let \(H(u,v)\) count the positions at which two words of the same
length differ. We use natural logarithms unless the base is indicated.

\begin{theorem}\label{thm:finite}
Let \(x_1,\ldots,x_s\) be real numbers with digit words
\(w_i=w_{b_i}(x_i)\). Each of the following conditions suffices for
\(\Q(x_1,\ldots,x_s)\) and \(\F\) to be linearly disjoint over \(\Q\).
\begin{enumerate}
\item[(i)] For some \(C\) there is a common sequence of pairs
\((n,M)\) with \(n\to\infty\) and \(M/n\to\infty\) along which
\[
                  p_{w_i[0,M)}(n)\le Cn\qquad(1\le i\le s).
\]
\item[(ii)] For some \(C\) there are arbitrarily large common lengths
\(M\) at which, for each \(i\), some \(v_i\in\calV_{b_i}(C,M)\) satisfies
\[
 H(w_i[0,M),v_i)\le C\log M.
\]
\end{enumerate}
\end{theorem}

Part (i) tests just one block length in each finite prefix. If
\(p_{w_i}(n)\le Cn\) in the entire words at arbitrarily large common
lengths \(n\), take \(M=n^2\). This gives Theorem~\ref{thm:main}
since a given relation uses only finitely many generators.
Similarly, part (ii) allows a field
generated by all numbers admitting such approximations at every
sufficiently large \(M\). The base, constant and threshold can depend
on the number. When good lengths are available only on a subsequence,
the common lengths in each assertion matter.

The two conditions give a lower bound on block counts and a lower
bound on the distance to simple words. For irrational \(x\in\F\),
Darling~\cite[Theorem~A, (11)]{Darling} proved the distance bound
below for comparison with infinite words of linear block complexity.
The finite version follows there too, by extending a word by zeros at
the cost of at most \(n\) additional length-\(n\) blocks. We can
apply both bounds without knowing whether \(x\) itself belongs to \(\F\).

\begin{corollary}\label{cor:errors}
Let \(x\) be a real irrational algebraic over \(\F\). Fix a base
\(b\ge2\), put \(w=w_b(x)\) and fix \(C\ge1\). There is an integer
\(L=L(x,b,C)\) such that
\[
 p_{w[0,Ln)}(n)>Cn \qquad\text{for all sufficiently large } n.
\]
Moreover,
\[
 \frac{1}{\log M}\min_{v\in\calV_b(C,M)} H(w[0,M),v)
       \longrightarrow\infty\qquad(M\to\infty).
\]
\end{corollary}

\begin{proof}
If no \(L\) works, take \(L=1,2,\ldots\) in turn, each time choosing
a failing \(n\) larger than the previous one. The pairs \((n,Ln)\)
satisfy Theorem~\ref{thm:finite}(i). Failure of the second assertion
would give part (ii), increasing \(C\) if necessary. Either way,
disjointness forces \(x\) to be transcendental over \(\F\) by the
argument following Theorem~\ref{thm:main}, a contradiction.
\end{proof}

For example, \(\sqrt{\pi}\) is irrational and satisfies \(X^2-\pi=0\)
over \(\F\). For each fixed \(C\ge1\), its first \(Ln\) decimal digits
already contain more than \(Cn\) distinct length-\(n\) blocks for
all large \(n\). The multiplier \(L\) depends only on \(C\).
We obtain no effective value for \(L\) or the threshold.

\subsection{A record that needs logarithmically many changes}\label{sec:overwrite}

Start with the binary record of \(\pi\) from Section~1. We will
make every finite binary word occur while keeping the frequency of
ones. We want even the best comparison word to require changes of
order \(\log M\) in the first \(M\) digits.

For \(j\ge1\), concatenate all \(2^j\) binary words of length \(j\)
in lexicographic order. Write \(N_j=j2^j\) for the length of the
result. Overwrite \(N_j\) digits starting at position \(2^{N_j}\)
with this list. For example, at position \(256\) we write
\(00\,01\,10\,11\). Since \(N_{j+1}\ge2N_j\), the intervals are
disjoint. If the last list started before \(M\) has index \(k\),
the number of overwritten positions is at most
\[
             \sum_{j=1}^k N_j\le 2N_k\le 2\log_2 M .
\]
The new word \(w\) has \(p_w(n)=2^n\) for every \(n\), yet the
frequency of ones is still \(\pi-3\). Its binary value \(z\) is
therefore irrational. The original record supplies a comparison word
at every length. By Theorem~\ref{thm:finite}(ii), \(z\) is
transcendental over \(\F\), and even \(\K(z)\) is linearly disjoint
from \(\F\) over \(\Q\).

Could another comparison word do much better? Fix \(C\ge2\) and
take any \(v\in\calV_2(C,M)\). Let \(j\) be the largest index whose
list is complete in the prefix. The list presents every length-\(j\)
word once in disjoint positions, whereas \(v\) offers at most \(Cj\)
distinct blocks of that length. Each such block is within \(j/4\)
changes of at most
\[
 \sum_{h\le j/4}\binom jh
 \le 3^{j/4}\sum_{h=0}^j\binom jh 3^{-h}
 =\bigl(4/3^{3/4}\bigr)^j
\]
words. Since \(4/3^{3/4}<2\), the \(Cj\) choices together cover
fewer than half the list for all large \(j\). The remaining words
cost at least \(2^{j-1}j/4=N_j/8\) changes in total. The next list
is incomplete, so \(\log_2 M\le N_{j+1}+1\le4N_j+1\). Thus
\[
       \min_{v\in\calV_2(C,M)}H(w[0,M),v)=\Theta_C(\log M).
\]
The original record gives the upper bound since \(n+1\le Cn\).
Whether part (ii) holds with a larger error allowance is a separate
question.

\section{From digits to rational approximations}\label{sec:digits}

A block with digits \(a_1,\ldots,a_r\) has value
\(z=\sum_{j=1}^r a_j b^{-j}\). If it occurs at offsets \(u\) and \(v\)
in a decomposition of a prefix, the two copies contribute
\[
                       z(b^{-u}+b^{-v}).
\]
The positions can change freely. The important saving is that we have
paid for the digits of the block only once. We will arrange the same
saving at arbitrarily high precision with a bounded number of rational
values \(z\). How small an error we can achieve will then depend on how
many shifts of these values we use.

\subsection{What has to be uniform}

For a nonzero rational \(a/c\) in lowest terms put
\(\heightof(a/c)=\log\max(\abs a,\abs c)\) and set \(\heightof(0)=0\).
For a finite set \(S\) of primes a positive rational \(S\)-unit has
the form \(\prod_{p\in S}p^{e_p}\) with \(e_p\in\Z\).
In particular every power of \(b\) is such a unit when \(S\) contains
the primes dividing \(b\).

Let \(n\) tend to infinity through an increasing sequence of integers.
Write \(\mathcal R\) for the ring of sequences of finite sums of
positive rational \(S\)-units with rational coefficients. More precisely,
each sequence in \(\mathcal R\) has a fixed finite \(S\), a bounded
number of terms at each \(n\), coefficients in a fixed finite subset
of \(\Q\), and units of height \(O(n)\). The bounds may depend on the
sequence. Sums and products obey the same conditions by taking unions
of prime sets and expanding products. Every member has height \(O(n)\)
by clearing the finitely many denominators.

For a tuple \((\theta_i)_{1\le i\le r}\) we seek a fixed number \(D\)
of rational weights \(z_j=z_j(n)\) with \(\heightof(z_j)=O(n)\) such that
for every positive integer \(A\) there are \(P_{ij,A}\in\mathcal R\)
with
\begin{equation}\label{eq:approx}
 \theta_i=\sum_{j=1}^D z_j P_{ij,A}+O_A(e^{-An})
                    \qquad(1\le i\le r).
\end{equation}
The weights are chosen \emph{before} \(A\). The number and sizes of
the shifts in \(P_{ij,A}\) can depend on \(A\). For instance, at a
fixed scale \(n\) one can use the same block values to describe both
the first \(10n\) digits and the first \(100n\) digits.

On common scales, tuples satisfying \eqref{eq:approx} can be combined
by concatenating the weight lists. Rational constants use the weight
\(1\). Sums and products also work, using pairwise products of the
weights for multiplication. Indeed each whole approximating sum is
bounded as \(n\to\infty\) at fixed \(A\), so multiplying two sums
preserves the error bound. Thus \eqref{eq:approx} passes to any finite
list of rational polynomial expressions in the given numbers.

\subsection{A bounded list of block values}

We need a decomposition in which both the number of different weights
and the number of terms in any short interval are controlled.
For a finite word \(v\) of length \(M\), put
\[
 [v]_b=\sum_{a=0}^{M-1} v_a b^{-a-1}.
\]
If \(2\le n\le M\), \(C\ge1\) and \(p_v(n)\le Cn\), then
\begin{equation}\label{eq:blocks}
 [v]_b=\sum_\nu b^{-s_\nu}Y_{\tau_\nu},\qquad s_\nu\in\Z_{\ge0}.
\end{equation}
There are \(O(C)\) rational weights \(Y_j\), each of absolute value
at most one and height at most \(n\log b\). Each interval of length
\(n\) contains \(O(C)\) starts \(s_\nu\), counted with multiplicity.
The implied constants are absolute.

Chen's finite factor lemma~\cite[Lemma~2.1]{Chen} gives \(O(C)\)
weights, \(O(C^2)\) starts per such interval and heights \(O_b(Cn)\)
when specialized to \(K=\Q\), \(x=1/b\) and the digit alphabet
divided by \(b\). Appendix~\ref{app:cuts} proves the sharper bounds
above by marking positions directly. Either set of bounds suffices
for the field theorem, where \(C\) is fixed.

Chen follows
the word through a graph of overlapping blocks and cuts it at the
vertices where the next letter can vary, as in Lyapunov
Weaver~\cite[\S3]{Weaver}. Short returns can cause many cuts in a
small interval. In a long run of short returns the word is periodic.
One can sum the whole run by subtracting two infinite periodic tails.
For example, seven digits \(0101010\) in base two have value
\[
 [0101010]_2=\frac13-2^{-7}\frac23 .
\]
The second tail starts in the opposite phase. Recording both phases
keeps the number of starts small while drawing the endpoint values
from a bounded list.

Suppose now that \eqref{eq:blocks} is available along scales with
\(M/n\to\infty\). Fix an integer \(L\ge1\). Keeping just the terms
with \(s_\nu<Ln\) costs \(O(CL)\) shifts and leaves a remainder
of size at most
\[
                 O\left(C\sum_{k\ge L} b^{-kn}\right)
                  =O(Cb^{-Ln}).
\]
This uses the bound on starts in each interval \([kn,(k+1)n)\).
For each \(A\), choose \(L\) with \(L\log b>A\).
The coefficients of the retained weights belong to \(\mathcal R\).
The list of weights itself comes from the \emph{whole} word \(v\) at
that scale, padded with zeros to fixed length, independently of \(L\).

For Theorem~\ref{thm:finite}(i), use the given prefixes
\(v_i=w_i[0,M)\) on a subsequence with increasing \(n\).
Whatever the fixed precision \(A\), choose one \(L\) with
\(L\log b_i>A\) for all \(i\). Eventually \(M\ge Ln\), so the digit
tail beyond the prefix is at most \(b_i^{-M}\le b_i^{-Ln}\) as well.
Adding the rational integer parts gives \eqref{eq:approx}.

\subsection{Finding a common scale despite errors}\label{sec:selection}

For part (ii), errors in the first \(n\) positions can all be stored
in one more rational weight per word, with denominator dividing
\(b_i^n\). Beyond position \(n\) we would like to pay for each error
separately as a single shift. We therefore need a choice of \(n\) for
which \([n,Ln)\) contains boundedly many errors for \emph{every fixed}
\(L\). Choosing a new \(n\) after seeing \(L\) would change the weights
in \eqref{eq:approx}.

\begin{lemma}\label{lem:scale}
Suppose \(E\) is a multiset of positions in \([0,M)\) with
\(\abs E\le B\log M\). For all sufficiently large \(M\) there is an
integer \(n\) with \(n\ge M^{1/4}/2\) and \(n\le M^{1/2}\) for which
\[
  \#\bigl(E\cap[n,2^t n)\bigr)\le (8B+1)t\qquad(t=1,2,\ldots).
\]
\end{lemma}

\begin{proof}
Put \(J=\floor{\log_2 M}\), \(j_0=\floor{J/4}\), and let \(D(j)\)
count errors strictly before \(2^j\). Choose an integer \(j\ge j_0\)
maximizing \(D(j)-(8B+1)j\). A maximum exists because \(D\) is
bounded. Comparison with \(j_0\) gives
\[
 j-j_0\le B\log M/(8B+1)\le (\log_2 M)/8 .
\]
With \(n=2^j\), comparison with \(j+t\) gives the error bound.
The size bounds follow from \(j_0=\floor{(\log_2 M)/4}\).
\end{proof}

Apply the lemma to the combined error lists of all \(s\) words
with \(B=sC\), and take a subsequence with increasing \(n\).
Use \eqref{eq:blocks} for the comparison words \(v_i\) at this \(n\).
Put \(e_{i,a}=(w_i)_a-(v_i)_a\) for \(0\le a<M\). For fixed \(L\)
and all large \(M\), the correction to \([v_i]_{b_i}\) is
\[
 \underbrace{\sum_{a<n} e_{i,a} b_i^{-a-1}}_{\text{one weight}}
 \ +\ \underbrace{\sum_{n\le a<Ln} e_{i,a} b_i^{-a-1}}_
                    {\text{boundedly many nonzero terms}}
 \ +\ O(b_i^{-Ln}).
\]
The middle sum belongs to \(\mathcal R\) by the lemma with
\(2^t\ge L\). This proves \eqref{eq:approx} also in part (ii).

\section{Eliminating a rational weight}\label{sec:arithmetic}

\begin{proposition}\label{prop:arith}
Suppose \((\theta_i)_{1\le i\le r}\) satisfies \eqref{eq:approx}.
If \(\beta_1,\ldots,\beta_r\in\F\) are linearly independent over
\(\Q\) and \(\sum_i\beta_i\theta_i=0\), then every \(\theta_i\) is zero.
\end{proposition}

A relation among the \(\theta_i\) makes one linear form in the
approximating terms very small. The number of terms can grow with
the requested accuracy \(A\). Thus the cost of keeping the other
forms in the Subspace Theorem could grow faster than the saving.

Following von Liechtenstein~\cite[\S\S2--3]{VL}, we multiply that
one form by many shifts and use every copy. The aim is to make a
fixed fraction of the forms small. The fraction may depend on the
number \(D\) of weights, which we know before choosing \(A\).
It must be independent of the number of shifts, which we do not.
With several bases we must also account for the sizes of the shifts
we replace. We deal with the two issues separately below.

\subsection{Arithmetic input}

We use the integer Subspace Theorem for curve periods in OpenAI
\cite{OAI}, with the coordinate forms at the finite places. Let
\(m\ge2\), let \(S\) be a finite set of primes, and let
\(L_1,\ldots,L_m\) be linearly independent linear forms in \(m\)
variables with coefficients in \(\F\). For every \(\varepsilon>0\)
the nonzero vectors \(X\in\Z^m\) satisfying
\begin{equation}\label{eq:ST}
 \prod_{i=1}^m |L_i(X)|\,
 \prod_{p\in S}\prod_{i=1}^m |X_i|_p
             \le \norm{X}^{-\varepsilon}
\end{equation}
lie in a finite union of proper rational linear subspaces.
Here \(\abs{p}_p=p^{-1}\). In particular, for a positive integer
\(u\) supported on \(S\), the finite product \(\prod_{p\in S}|u|_p\)
is \(1/u\). This cancellation will pay for the shifts.

\subsection{Grouping shifts that have constant ratio}

Two sequences of shifts may differ by a constant factor. For instance,
\(2^{-n}\) and \(4^{-\floor{n/2}}\) have ratio \(1\) or \(1/2\)
according to parity. A rational relation between these two coordinates
on even scales would tell us nothing about the weights. We first
identify all such coincidences.

\begin{lemma}\label{lem:units}
Let \(u_1,\ldots,u_k\) be sequences of positive rational \(S\)-units
of height \(O(n)\). After passage to a subsequence there is a finitely
generated free abelian group \(G\) and a family of positive rational
\(S\)-unit sequences \(U_g\) indexed by \(g\in G\) such that
\begin{enumerate}
\item \(U_0=1,\ U_{g+h}=U_gU_h\), and \(\heightof(U_g)=O_g(n)\).
Each \(u_i\) is eventually a fixed rational multiple of some \(U_g\).
\item The limit \(\lambda(g)=\lim n^{-1}\log U_g\) exists. There is
a translation-invariant total order on \(G\) in which
\(\lambda(g)<\lambda(h)\) implies \(g<h\).
\item Any fixed nontrivial rational linear combination of finitely
many distinct \(U_g\) is nonzero for all sufficiently large \(n\).
\end{enumerate}
\end{lemma}

\begin{proof}
Pass to a subsequence on which each \(n^{-1}\log u_i\) converges.
For each \((e,c)\in\Z^k\times\Q_{>0}\), consider the test
\(\prod_i u_i^{e_i}=c\). Successively retain an infinite subsequence
with one outcome for each test, and take a diagonal subsequence.
Every test now has an eventually constant outcome.

Quotient \(\Z^k\) by the subgroup of exponents giving an eventually
constant product. The quotient \(G\) has no torsion, since a positive
number is determined by any fixed positive integral power. Lift a
basis of \(G\) to \(\Z^k\) and take the corresponding products of
the \(u_i\), using integer powers of these products to define \(U_g\).
This gives the first assertion. The limits define a homomorphism
\(\lambda:G\to\R\). Order first by \(\lambda\) and break ties by
lexicographic order in the chosen basis.

For distinct \(g,h\) the ratio \(U_g/U_h\) takes each rational value
only finitely often. Suppose a fixed nontrivial linear combination
vanishes infinitely often. Take a shortest such relation, omitting
terms with zero coefficients. On an infinite subsequence it has
no proper vanishing subsum. Divide by one term and move it to the
other side. The remaining ratios solve a fixed nondegenerate
\(S\)-unit equation. There are only finitely many such tuples by
Evertse, Schlickewei and Schmidt~\cite[Theorem~1.1]{ESS}, applied
to a finite direct power of the group of rational \(S\)-units.
For a single remaining ratio this is immediate. A ratio would
therefore repeat infinitely often, a contradiction.
\end{proof}

\subsection{The proof by elimination}

\begin{proof}[Proof of Proposition~\ref{prop:arith}]
Suppose some \(\theta_i\ne0\). Among all representations
\eqref{eq:approx} on all infinite subsequences of the original
scales, take one with \(D\) minimal. Then \(D\ge1\). Write
\(z_j=Z_j/B\) with integers \(Z_j\) and one positive common
denominator \(B\). For some fixed \(C\ge1\),
\[
              B,\ \abs{Z_1},\ldots,\abs{Z_D}\le e^{Cn}.
\]
This follows by taking the product of the \(D\) denominators.
The next choice leaves room for at most \(2D\) coordinates per
small form, as we will show below. Fix an integer
\begin{equation}\label{eq:choice}
                         A>(2D+1)C+3 .
\end{equation}
Write \(P_{ij}=P_{ij,A}\). The assumed relation gives
\begin{equation}\label{eq:rho}
 F_j=\sum_i\beta_i P_{ij},\qquad
 \rho=\sum_j Z_j F_j=O_A(e^{(C-A)n}).
\end{equation}

At this one precision, take the union \(S\) of the prime sets for
all the \(P_{ij}\). Pass to a subsequence fixing the number of
terms and their rational coefficients in each sum. Apply
Lemma~\ref{lem:units} to the units in the sums, also including
\(2^n\) and adding \(2\) to \(S\). The extra unit will ensure that
we have at least two coordinates.

For all sufficiently large \(n\), collecting terms gives
\[
 P_{ij}=\sum_{g\in T} a_{ijg}U_g,\qquad
 F_j=\sum_{g\in T} c_{jg}U_g,\qquad
 c_{jg}=\sum_i\beta_i a_{ijg},
\]
where \(T\) is finite and \(a_{ijg}\in\Q\) are fixed. Retain in \(T\)
only the \(g\) with some \(a_{ijg}\ne0\). By rational independence
of the \(\beta_i\), a term occurring in any \(P_{ij}\) survives in
\(F_j\).

Some \(g\in T\) has \(\lambda(g)\ge-C\). Otherwise, since the
support is finite and \(|z_j|\le e^{Cn}\), all approximating sums
in \eqref{eq:approx} would tend to zero. Take the largest \(q\in T\)
and choose \(j_0\) with \(c_{j_0q}\ne0\). The order gives
\begin{equation}\label{eq:pivot}
                        U_q\ge e^{-(C+1)n}
\end{equation}
eventually. This lower bound depends only on the original height
bound, even though the other terms could be far smaller.

\subsection*{Making many independent copies}

For a simple example, if the shifts in a form are \(1,u,v\),
multiplication by \(u^a v^b\) with \(a,b\ge0\) and \(a+b\le l\)
gives copies using only monomials of degree at most \(l+1\).
For independent generators the ratio of the two monomial counts
is \((l+1)/(l+3)\). In general we count distinct elements of \(G\)
and need only a ratio of at least \(1/2\).

Let \(\tau\) be the class of \(2^n\). Let \(T_l\) consist of sums
of at most \(l\) elements of \(T\cup\{\tau\}\), with repetitions
allowed and the empty sum included. The bound
\(\abs{T_l}\le(l+1)^{\abs T+1}\) precludes doubling at every step.
Fix \(l\ge0\) such that, on putting \(H=T_l\) and \(J=T_{l+1}\),
\[
             d=\abs J\le 2\abs H=2h,\qquad h=\abs H .
\]
We have \(d\ge2\) and \(H+T\subset J\). Use \(m=Dd\) variables
\(X_{j,t}\), \(1\le j\le D,\ t\in J\). For \(a\in H\) take the form
\begin{equation}\label{eq:rows}
          L_a(X)=\sum_{j=1}^D\sum_{g\in T} c_{jg}X_{j,a+g}.
\end{equation}
In block \(j_0\) its last nonzero entry is in column \(a+q\).
These columns are distinct, and the minor with rows ordered by \(a\)
and columns by \(a+q\) is triangular with diagonal \(c_{j_0q}\).
Complete the \(h\) forms by all coordinate forms except the
\(h\) pivots \(X_{j_0,a+q}\). We have obtained \(m\) independent
forms over \(\F\), with \(h/m\ge1/(2D)\). This is the ordered
shift argument of Chen~\cite[Lemma~4.3]{Chen}, here applied to
coefficients in \(\F\).

\subsection*{The cost of the omitted columns}

Choose a common positive denominator \(Q\) of the \(U_t\), \(t\in J\),
supported on \(S\), with \(\log Q=O_A(n)\). The product of their
denominators works since \(J\) is now fixed. In \eqref{eq:ST} use
the integer vector
\[
                     X_{j,t}=Z_j Q U_t .
\]
It is eventually nonzero by \eqref{eq:approx} and has
\(\norm X\le e^{Kn}\) for some fixed \(K\ge1\) chosen after \(A,l\).
The finite-place product for coordinate \((j,t)\) is at most
\(1/(Q U_t)\). A retained coordinate form therefore costs at most
\(\abs{Z_j}\le e^{Cn}\).

At infinity the replacement row \(L_a\) has value \(Q U_a\rho\).
Pair it with the finite-place factors of its omitted column.
The resulting bound is
\[
                 \frac{Q U_a\abs{\rho}}{Q U_{a+q}}
                         =\frac{\abs{\rho}}{U_q}.
\]
This is why the positions of the pivots matter. Their common factor
\(U_q\) satisfies \eqref{eq:pivot}, whereas an arbitrary choice of
independent columns would give no such estimate. The entire
left side of \eqref{eq:ST} is at most
\begin{align*}
 e^{Cn(m-h)}\left(\frac{\abs{\rho}}{U_q}\right)^h
 &\ll_A \exp\bigl((C(m-h)+(2C+1-A)h)n\bigr)\\
 &\le \exp\bigl(((2D+1)C+1-A)hn\bigr).
\end{align*}
By \eqref{eq:choice} the product is at most \(e^{-n}\) eventually.
Now \eqref{eq:ST} applies with \(\varepsilon=1/K\).

\subsection*{One relation for all precisions}

On an infinite subsequence one proper rational subspace contains
the vectors \(X\). Take one fixed nonzero rational equation for it.
Dividing by \(BQ\) gives
\begin{equation}\label{eq:relation}
          \sum_{j=1}^D z_j R_j=0,\qquad
          R_j=\sum_{t\in J} r_{jt}U_t,\qquad r_{jt}\in\Q .
\end{equation}
Renumber the weights so that the row \((r_{Dt})_{t\in J}\) is nonzero.
Lemma~\ref{lem:units} ensures that \(R_D\ne0\) eventually.

Solving for \(z_D\) introduces the denominator \(R_D\). We put it
in the remaining weights, where we need only a height bound. Putting
it in the coefficients would require expressing a quotient of sums
of units as another short sum. Since \eqref{eq:relation} involves
the same weights at all precisions, for \emph{every} positive
integer \(A'\) we have
\[
 \sum_{j=1}^D z_jP_{ij,A'}
    =\sum_{j<D} \frac{z_j}{R_D}
                  \bigl(R_DP_{ij,A'}-R_jP_{iD,A'}\bigr).
\]
The parentheses belong to \(\mathcal R\). The new weights
\(z_j/R_D\) have height \(O(n)\), since \(R_D\) is one fixed
member of \(\mathcal R\). Their height bound may have increased,
but it is independent of \(A'\). The error in \eqref{eq:approx}
has not changed. We have removed a weight, contradicting minimality
of \(D\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Given a linear relation on rationally independent elements
\(\beta_i\) of \(\F\) with coefficients in \(\Q(x_1,\ldots,x_s)\),
clear a common nonzero denominator. The coefficients are now
polynomial values in the \(x_i\) over \(\Q\). Section~\ref{sec:digits}
gives \eqref{eq:approx} for this tuple on common scales in both
cases. Proposition~\ref{prop:arith} makes each coefficient zero.
\end{proof}

\section{Verification}

The field theorems use the stated Subspace Theorem~\cite{OAI} and the
unit equation theorem~\cite{ESS}. Appendix~\ref{app:cuts} proves the
case of Chen's decomposition we use. Corollary~\ref{cor:bases} and
the opening example also use Chen's independence theorem~\cite{Chen}.
The Lean declaration cited in~\cite{OAI}
covers the arithmetic input \eqref{eq:ST}.

On 22 December 2026 a separate AI reviewer checked the initial draft
and then the revision including Theorem~\ref{thm:finite}(i),
Corollary~\ref{cor:errors}, Section~\ref{sec:overwrite} and
Appendix~\ref{app:cuts}. Both reviews preceded the Lean proofs and
found no gap assuming the cited theorems.

Run \texttt{python3 checks/check.py} in the extracted verification
archive. The program certifies the displayed digits using rational
bounds for \(\pi\), checks the lists and distance bounds in
Section~\ref{sec:overwrite}, verifies the periodic subtraction and tests
Lemma~\ref{lem:scale} on \(65{,}536\) error patterns. For \(127\) sets
of shifts supported on the primes 2 and 5, it checks the triangular
minor in \eqref{eq:rows} and the product after pairing the omitted
columns. It also tests the elimination identity at several precisions
and reconstructs finite words by the rule in Appendix~\ref{app:cuts}.
These are finite checks of the examples and identities.

\section{Lean}

The \href{https://github.com/twinheterodox/diophantine-approximation/blob/25944ef4c0d395842d35b68da86f5e27894f5aa8/curve-periods-and-digits/lean/README.md}{Lean formalization} gives a conditional reduction
of Theorems~\ref{thm:main} and~\ref{thm:finite}, the extension to
generators allowing \(O(\log M)\) changes and both bounds in
Corollary~\ref{cor:errors}. It assumes the integer Subspace Theorem
\eqref{eq:ST}, a sequence field with the lifting and limit properties
adapted from Chen~\cite[\S4]{Chen} and Chen's finite decomposition
\cite[Lemma~2.1]{Chen}. Lean uses the sequence field to group
shifts and proves the limiting inequality by applying \eqref{eq:ST}
to integer representatives.

For finite families in Corollary~\ref{cor:bases}, including bases
\(2\) and \(10\), Lean also assumes Chen's Theorem~3. The decimal
bound for \(\sqrt{\pi}\) uses \(\pi\in\F\). Adjoining \(\pi\) in
Corollary~\ref{cor:bases} uses both \(\pi\in\F\) and its transcendence.
The ten checked statements exclude the opening examples, the infinite
family of prime bases, Section~\ref{sec:overwrite} and the proof in
Appendix~\ref{app:cuts}.

\appendix
\section{A direct proof of the finite decomposition}\label{app:cuts}

We prove \eqref{eq:blocks} with the bounds stated there. The proof
uses two ideas from the theory of words. Cassaigne, Frid, Puzynina
and Zamboni~\cite[\S3.1]{CFPZ} use a bounded set of marker words to
choose cuts. Kempa and Kociumaka~\cite[Construction~8.1 and
Fact~8.4]{KK} use minima of randomly ordered blocks to choose
positions consistently. Here we count the distinct contexts at the
chosen positions. This bounds the number of different rational
weights, however long the word is. To control starts within a short
interval, we also arrange that two cuts with the same context must be
far apart.

\paragraph{Choosing cuts.}
For \(n<21\) just take the digits one at a time. There are at most
\(p_v(n)+n-1\) distinct digits, since only the last \(n-1\) positions
cannot start an \(n\)-block. The weights are the digits divided by
\(b\), with at most \(n\) starts per interval of \(n\) positions.

For \(n\ge21\), put \(r=\floor{n/21}\) and append zeros to \(v\)
to obtain an infinite word \(w\). At most \(n\) new length-\(n\)
blocks appear, including the all-zero block. Every length-\(21r\)
block extends to length \(n\), so \(p_w(21r)\le (C+1)n\).
We use \(r\) digits to the left of a cut and \(20r\) to its right
as its context. This will let us recognize the next cut if it lies
within \(10r\) positions. Longer gaps will have periodic interiors.

Write \(W_j=w[j,j+8r)\) and give the distinct \(W_j\)'s a uniformly
random total order. Cut at zero. For \(j\ge r\), cut at \(j\) if
at least one of the lists
\[
          W_j,\ldots,W_{j+r}\qquad\text{and}\qquad W_{j-r},\ldots,W_j
\]
has pairwise distinct entries with \(W_j\) least. This test depends
only on the context \(w[j-r,j+20r)\). For each distinct context
the chance of a cut is at most \(2/(r+1)\). The expected number of
distinct selected contexts apart from the initial cut is at most
\[
               \frac{2(C+1)n}{r+1}<42(C+1).
\]
Fix an order attaining at most this bound.

Two occurrences of the same selected context are more than \(r\)
positions apart. Otherwise the forward test at the earlier position
and the backward test at the later position both see a duplicate.
The test outcomes agree at the two positions, so neither position
could be selected. Since \(n<21(r+1)\), each selected context occurs
at most 21 times in an interval of length \(n\). Thus the interval
contains \(O(C)\) cuts. The initial cut has its own context,
the first \(20r\) letters. There are only finitely many cuts since
the word ends in zeros.

\paragraph{What an interval without cuts tells us.}
If \(i\ge r\) and there is no cut in \([i,i+2r]\), two of
\(W_i,\ldots,W_{i+2r}\) agree. Indeed, if they were all distinct,
the least would have at least \(r\) successors or \(r\) predecessors
in the list and would give a cut. Equality at distance \(p\le 2r\)
makes the central block \(w[i+2r,i+8r)\) periodic with period \(p\).
Indeed, the equal copies together form a word of period \(p\)
containing this whole block.

For consecutive \(i\) these central blocks overlap in \(6r-1\)
letters. Their periodic continuations agree, since two doubly
infinite periodic words of periods \(p,q\) agreeing on \(p+q\)
consecutive letters coincide. Indeed, the first then agrees with
its shift by \(q\) at \(p\) consecutive positions and hence
everywhere. Agreement with the second propagates by \(q\).

\paragraph{One weight for each end.}
Let \(a\) be a cut and \(c\) the next cut, with \(c=\infty\) at the
last gap. The context at \(a\) determines every cut through \(a+10r\),
since the tests need at most \(9r\) letters to their right. When
\(c-a\le10r\), use \(b^{-a}[w[a,c)]_b\).

If \(c-a>10r\), use the cut-free intervals starting at
\(i=a+r,\ldots,c-2r-1\), continuing indefinitely when \(c=\infty\).
Their central blocks show that \(w\) is periodic with period at
most \(2r\) on
\[
                         [a+3r,c+6r-1).
\]
Form \(U_a\) from the \(3r\) digits starting at \(a\) followed by
this periodic continuation forever. Its first \(4r\) periodic digits
determine the continuation uniquely by the overlap argument. Hence
the context at \(a\) determines \(U_a\).

For finite \(c\), let \(V_c\) be the value of the pure periodic
continuation starting at \(c\). The periodic interval extends at
least \(4r\) letters past \(c\). Thus the context at \(c\) determines
\(V_c\), even though the length of the gap can vary. The contribution
of the gap is exactly
\[
                      b^{-a}U_a-b^{-c}V_c .
\]
For \(c=\infty\) use only the first term. These equalities sum
convergent series and hold even for a repeated digit \(b-1\).

Each context supplies at most one weight for the following gap
and one negative weight for the preceding gap. This gives \(O(C)\)
distinct weights and at most two terms at each cut, hence \(O(C)\)
starts per interval of length \(n\). The weights have absolute value
at most one. The short blocks have denominators dividing
\(b^{10r}\), and the other denominators divide \(b^{3r}(b^p-1)\)
for some \(p\le2r\). Both denominators are at most \(b^n\), giving
the claimed height bound.

\end{document}